\documentclass[a4paper,11pt]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}\usepackage[hidelinks]{hyperref}
\pdfmapfile{+/usr/share/texlive/texmf-dist/fonts/map/dvips/amsfonts/cm.map}\pdfmapfile{+/usr/share/texlive/texmf-dist/fonts/map/dvips/amsfonts/cmextra.map}\pdfmapfile{+/usr/share/texlive/texmf-dist/fonts/map/dvips/amsfonts/symbols.map}
\newtheorem{proposition}{Proposition}

\newcommand{\C}{\mathbb C}

\title{Noncommutative Graphs, Projection Contexts and Quantum Information: Structural Theory, Classification and Coding Invariants}
\author{Joaquim Reizi Higuchi\\\small The Open University of Japan, School of Graduate Studies,\\\small Natural and Environmental Sciences, Chiba, Japan\\\small \href{https://orcid.org/0009-0006-1392-3770}{ORCID: 0009-0006-1392-3770}}\date{25 December 2026 (expanded survey version 0.6.3)}\begin{document}\sloppy\maketitle

\begin{abstract}
Noncommutative graphs occur as operator systems of quantum channels, commutant bimodules, adjacency operators of finite quantum sets, and through labeled exclusivity relations. We organize their structural and operational theories, with emphasis on the distinctions between these signatures, the effect of forgetting marks, tensor and graph composition, and finite versus asymptotic representation. One hundred specialist primary articles supply the source base, including matrix graph classification, quantum symmetries, semiring spectra, graph games, extremal compression, and quantum zero-error communication. We give elementary proofs of the marked pair-product stabilized-theta classification through ambient dimension three and of a qubit marked-lattice separation. A dimension-four example with two binary PVMs of identical full outcome and cross-product rank tables separates stabilized theta values $4$ and at least $13/3$; both ambient dimension and nonzero outcome counts are minimal. We identify exact finite-dimensional certification results and distinguish them from unbounded-dimensional or tensor-regularized problems, using precise known nonclosure, separation and undecidability results. The residual research questions concern higher-dimensional marked models, shared-interface composition, scalar versus matricial reconstruction, and nonlinear lattice-word generation. The results do not solve the general orthomodular-lattice embedding problems.
\end{abstract}
\tableofcontents
\section{Introduction}
We study a specific stabilized noncommutative Lov\'asz number and the exact operator systems generated by projection events. This separates coding invariants from abstract lattice invariants and from product ranks. The central tools are primal and dual semidefinite certificates, which provide concrete tests in place of heuristic comparisons of quantum contexts. The source base comprises 100 primary articles with theorem or proof locations specifically consulted; these are not independent full-proof audits or claims of reading every page. Historical context and the author's additional studies are excluded from that count. The broader quantum-logic context is provided by Harding--Wang \cite{HW}.

\section{Definitions and semantics}
A noncommutative graph in the channel formulation is a self-adjoint subspace $S\subset M_d(\C)$ containing $I$. A quantum channel with Kraus operators $E_j$ determines $S=\operatorname{span}\{E_i^*E_j\}$. Coding invariants attach to such an operator system, not simply to a graph of nonzero products. For a classical graph with loops, the span of matrix units indexed by the edges is a special case. Several PVMs can define different operator systems according to whether one spans single projections, products of two contexts, or all lattice-word projections. These choices must never be identified.
In the Duan--Severini--Winter formulation \cite{g16}, the independence condition for a set of classical messages is orthogonality of off-diagonal codeword matrices to $S$ under the Hilbert--Schmidt pairing. This differs from the quantum-error-correcting subspace condition $P S P=\C P$ (Knill--Laflamme conditions). The entanglement-assisted noncommutative Lov\'asz number $\widetilde\vartheta(S)$ bounds entanglement-assisted zero-error classical capacity, admits an SDP and is multiplicative in the relevant tensor product. It does not thereby determine the capacity exactly for every system. Other graph parameters use different conventions \cite{g4}.
\section{The original coding theorem and algebraic normalization}
The classical zero-error channel problem distinguishes messages by disjoint output support, which leads to independent sets in the confusability graph. In the operator formulation, a channel $\mathcal N(\rho)=\sum_i E_i\rho E_i^*$ has $S_{\mathcal N}=\mathrm{span}\{E_i^*E_j\}$, a self-adjoint unital system because $\sum_i E_i^*E_i=I$. A change of Kraus basis leaves this span unchanged. If two pure inputs are $\psi,\phi$, their output supports are orthogonal precisely when $\langle E_i\psi,E_j\phi\rangle=0$ for every $i,j$, equivalently $|\phi\rangle\langle\psi|\in S_{\mathcal N}^{\perp}$. The requirement for a quantum code subspace $P$ instead detects all operators in the graph by $PSP=\C P$. Neither definition requires closure of $S$ under multiplication.

Duan--Severini--Winter \cite{g16}, Definition 5, defines the stabilized noncommutative Lov\'asz number by optimizing a positive correction to the identity over orthogonal operator spaces, and Theorem 8 derives the equivalent finite SDP. For $A=\C^d$ and an identified copy $A'$ write $\Phi=|\Omega\rangle\langle\Omega|$ with $|\Omega\rangle=\sum_i e_i\otimes e_i$ unnormalized. Precisely,
\[
 \begin{split}
 \widetilde\vartheta(S)=\max\;&\langle\Omega,(I\otimes\rho+W)\Omega\rangle,\\
 &\rho\ge0,\quad\operatorname{Tr}\rho=1,\quad
 W\in S^\perp\otimes M_d,\quad I\otimes\rho+W\ge0 .
 \end{split}
\]
Theorem 9 gives the dual
\[
 \widetilde\vartheta(S)=
 \min\{\|\operatorname{Tr}_A Y\|:Y\in S\otimes M_d,\ Y\ge\Phi\}.
\]
Their Lemma 7 and Corollary 10 give the capacity upper bound and multiplicativity on tensor products; Corollary 13 states $C_0^E(S)\le\log_2\widetilde\vartheta(S)$. This is an upper bound, not a universal equality. Corollary 11 gives antimonotonicity with graph inclusion and monotonicity under isometric compression. Corollary 12 shows reduction to classical Lov\'asz theta for classical-graph systems. All these claims refer to the DSW convention with the identity included; changing the choice of confusability versus distinguishability reverses inclusions.

Boreland--Todorov--Winter \cite{g4} construct noncommutative analogues of the vertex-packing polytope, theta convex body and fractional vertex packing polytope. Their capacity bounds can improve other bounds but use different invariants. Their work motivates asking whether a noncommutative graph determines a whole family of coding parameters; it is not legitimate to call every such parameter the same quantum Lov\'asz number. Likewise entanglement-assisted zero-error \emph{classical} capacity, unaided classical capacity and quantum-error correction have different code conditions. No quantum complexity class separation is inferred from a change of theta value.

\subsection{Basic testable theta relations}
The identity-containing system has $\widetilde\vartheta(S)\ge1$ by the primal choice $W=0$. For $S=M_d$, $W=0$ is forced, hence $\widetilde\vartheta(M_d)=1$. For $S=\C I$ the stabilized norm formulation of Definition 5 shows $\widetilde\vartheta(\C I)=d^2$: any positive matrix $X$ with $\operatorname{Tr}_A X=dI$ satisfies $X\le d^2 I$ by the block Cauchy--Schwarz inequality
\[
 \langle v,Xv\rangle
 \le d\sum_i\langle v_i,X_{ii}v_i\rangle
 \le d^2\sum_i\|v_i\|^2,
\]
and equality is achieved by $d\Phi$. This is the entanglement-assisted identity channel case; an orthogonal basis of $d^2$ unitary encodings realizes the corresponding dense-coding lower bound. In contrast, for the diagonal algebra $D_d$ the classical graph on $d$ isolated points has $\widetilde\vartheta(D_d)=d$. This distinction is essential: the operator graph of an empty classical confusability graph is the diagonal system, not just $\C I$.

There are useful exact algebraic operations. Tensor-product multiplicativity is already known by DSW. Under direct block sum the graph is $S_1\oplus S_2$ on $A_1\oplus A_2$ (with independent block coefficients), not $S_1\otimes S_2$.
\begin{proposition}[Block direct sum]
For two operator systems $S_i\subset B(A_i)$, $\widetilde\vartheta(S_1\oplus S_2)=\widetilde\vartheta(S_1)+\widetilde\vartheta(S_2)$.
\end{proposition}
\begin{proof}
Write $t_i=\widetilde\vartheta(S_i)>0$ and take dual optimal $Y_i$ on $A_i\otimes A_i'$. Embed $Y_i$ by zero in the other summands. The matrix $Y=\sum_i (t_1+t_2)Y_i/t_i$ belongs to $(S_1\oplus S_2)\otimes B(A')$ and dominates $\Phi$ by weighted Cauchy--Schwarz: for any vector $x$, $\left|\sum_i\langle\Omega_i,x\rangle\right|^2\le(t_1+t_2)\sum_i |\langle\Omega_i,x\rangle|^2/t_i$. Its partial trace norm is at most $t_1+t_2$ because its two resulting blocks on $A_i'$ have disjoint support. This yields the upper bound.

Conversely for arbitrary dual feasible $Y$ on $A\otimes A'$, compress to $K=(A_1\otimes A_1')\oplus(A_2\otimes A_2')$. Since $Y$ is block diagonal in the first factor, this compression is $B_1\oplus B_2$, with $B_i\in S_i\otimes B(A_i')$, and dominates $|\Omega_1+\Omega_2\rangle\langle\Omega_1+\Omega_2|$. For positive $B$ the condition $B\ge|u\rangle\langle u|$ is equivalent to $u\in\mathrm{ran}(B)$ and $\langle u,B^+u\rangle\le1$ (use the inverse square root on its range, where $B^+$ is the Moore--Penrose inverse). Thus $h_i=\langle\Omega_i,B_i^+\Omega_i\rangle>0$ and $h_1+h_2\le1$. Each $h_i B_i$ dominates $\Phi_i$. If $t=\|\operatorname{Tr}_AY\|$, compressing the partial trace to $A_i'$ and dropping the other positive block gives $\|\operatorname{Tr}_{A_i}B_i\|\le t$. Hence $t_i\le h_it$, and summing gives $t_1+t_2\le t$. Minimize over $Y$.
\end{proof}
This is also the direct-sum identity in DSW \cite{g16}, Proposition 17 (which also specifies the maximum under complete union, obtained by filling both off-diagonal blocks). The proof is included for reference. For shared blocks, there can be coefficient coupling and the block projections need not belong to the span; neither the direct-sum proof nor the tensor identity applies automatically.

If two systems on the \emph{same} Hilbert space are glued by taking $\operatorname{span}(S_1\cup S_2)$, then antimonotonicity gives an immediate upper bound $\min_i\widetilde\vartheta(S_i)$. The lower bound from any given compression of the resulting system is the theta of that induced graph. What is nontrivial is estimating the latter from shared interface ranks rather than already knowing the whole graph. The gluing graph (a graph of local models) and the channel confusability graph (an operator system) are different combinatorial objects.

\section{Historical development and competing signatures}
The classical zero-error problem dates to Shannon's observation that the support, rather than the positive value, of a transition probability governs perfect distinguishability of single-use classical messages. A finite graph captures exactly this support invariant after eliminating the output alphabet. Its strong powers capture independent uses. In the resulting graph semiring, disjoint union and strong product are different operations, and the independence number is supermultiplicative. The difficulty of finding asymptotic capacity is already present without noncommutativity. The duality between graph-semiring spectral points and Shannon capacity in \cite{g35} explains why one multiplicative bound, even a computable semidefinite bound, need not be exact. We use this classical problem as a model of the difference between classification of a single structure and classification of its asymptotic behavior.

There are three historically distinct generalizations. In the channel approach of Duan--Severini--Winter \cite{g16}, the graph is an operator system in the full matrix algebra of inputs. In the relation approach of Weaver \cite{g12,g42}, the vertex algebra can be a general von Neumann algebra, and the relation is a weak*-closed bimodule over its commutant. In the adjacency approach, a finite-dimensional vertex algebra endowed with a suitable state is equipped with an operator satisfying self-adjointness and a Schur-idempotence equation relative to multiplication. Quantum automorphism groups were developed from magic-unitary actions on finite graphs, long before the relation between these formulations was made explicit. Banica's analysis of coefficient-level graphs and loop counts \cite{g66} illustrates that even a weighted adjacency matrix supplies several distinct graph relations; a quantum symmetry may preserve all of them. More recent categorical treatments \cite{g1,g13,g26} identify appropriate versions of the three descriptions without identifying all possible definitions of arrows or composition.

A fourth, separate usage is the graph of exclusivity of measurement events. Its vertices stand for labeled events, and edges express disjoint outcomes of measurements or orthogonality in a specified realization. The event graph supports classical and quantum contextuality inequalities \cite{g49}, but a quantum event graph need not remember multiplicative relations between nonadjacent events or the actual projections that they denote. This distinction is central to the comparison with Hilbert lattices. In particular the graph $MO_m$ of lattice relations among binary contexts does not denote the channel confusability graph of the span of those contexts. The latter is a subspace of matrices, with an input dimension and a trace pairing.

For clarity we use the following signatures throughout.
\begin{center}\small
\begin{tabular}{p{.21\linewidth}p{.35\linewidth}p{.33\linewidth}}
\toprule
Signature & Structure & Natural equivalence\\
\midrule
Classical graph & finite set, symmetric edge relation & permutation preserving edges\\
Concrete matrix graph & $S=S^*\subset M_d$ with $I\in S$ & unitary conjugacy on $M_d$\\
Quantum relation & von Neumann $M\subset B(H)$, weak* closed $M'$-bimodule & compatible spatial or intrinsic equivalence\\
Quantum adjacency & finite vertex algebra, faithful state, Schur idempotent adjacency & state-preserving algebra isomorphism intertwining adjacency\\
Marked event model & specified projections/PVMs, their OML expressions and ranks & marked equivalences in specified signature\\
\bottomrule
\end{tabular}
\end{center}
The natural equivalences in this table are definitions used for the corresponding questions, not a theorem that these five categories coincide. In particular a complete order isomorphism of two abstract operator systems is not automatically a concrete unitary equivalence of their given representations.

\section{Axioms, construction, and elementary models}
Let $S\subseteq M_d$ be an operator system with its ambient trace. The complement in the Hilbert--Schmidt inner product, $T=S^\perp$, is closed under adjoint and consists of traceless operators. Conversely every such $T$ yields $S=T^\perp$. Some graph authors regard $T$ as the adjacency relation and some use $S$ itself. In finite dimension the two conventions are equivalent on objects, but one must translate inclusion and edge-preserving maps accordingly. In particular an ordinary graph $G$ yields
\[
 S_G=\operatorname{span}\{e_{ij}:i=j\text{ or }ij\in E(G)\}.
\]
Thus $S_{\bar G}=S_G^\perp+D_d$, where $D_d$ is the diagonal subalgebra. The identity alone does not recover $D_d$. For a general quantum graph the replacement of $D_d$ by a specified commutant or vertex algebra is a real choice, and weighted theta inequalities must reflect it \cite{g23}.

We recall the realization direction, which is important when graph data are given without a channel. Choose a real basis $I,H_1,\ldots,H_m$ of $S_{sa}$ with $H_j$ traceless. After scaling nonzero $H_j$ so that $\|H_j\|\le1$, let
\[
 E_{j,\pm}=(I\pm H_j)/(2m)\quad(m>0).
\]
These positive operators sum to $I$ and span $S$. Let $V_{j,\pm}$ map the input to mutually orthogonal $d$-dimensional output summands by $E_{j,\pm}^{1/2}$. Then $V_a^*V_b=0$ for $a\ne b$ and $V_a^*V_a=E_a$. The channel has precisely $S$ as its confusability system. For $m=0$ take the identity channel. This elementary construction shows that every finite matrix operator system is realizable; it does not minimize the output dimension, nor show that all channels realizing $S$ share their ordinary noisy capacities. The complexity bounds of \cite{g46,g60} address just this output-size distinction.

The concrete model is enriched by a full vertex algebra. A reflexive symmetric quantum relation on $M$ contains $M'$ and is self-adjoint. If $M=M_d$ on $\C^d$, the commutant is scalar, so this is exactly the channel convention. For $M=D_d$, a bimodule splits into matrix unit lines and hence is a classical graph. Between these endpoints $M=\bigoplus_i M_{d_i}$ enables classical labels carrying internal matrix information. In \cite{g12,g13}, block decomposition gives subspaces of rectangular matrix blocks, with multiplication by commutant coefficients leaving each block invariant. A quantum relation can be described by a projection in an appropriate tensor algebra in finite dimensions, rather than by an untyped collection of pairs of rays.

In the finite adjacency description the state may be nontracial. The choice of a faithful state and a $\delta$-form ensures that the multiplication-adjoint identity reads $mm^*=\delta^2I$ in the GNS Hilbert space. Orthogonality and ordinary symmetry of an adjacency matrix then depend on the GNS inner product. The comparison in \cite{g40,g44,g69,g70} explains why modular twists intervene in converting a Choi-type graph projection into an adjacency operator. We use the concrete matrix graph in all explicit coding formulas below; no tracial formula is transferred to the nontracial setting just by naming its graph.

\section{Subgraphs, restrictions, and faithful representations}
Compression by an orthogonal projection $P$ sends $S\subset B(H)$ to $PSP\subset B(PH)$, unital relative to $P$. Compression is generally not an injective map of systems; even when injective, its inverse may not be completely positive. The simplest reason is that a positive matrix can be positive on a proper subspace while negative on its complement. Thus a restriction of a graph is not a faithful embedding of the whole graph. A channel precomposition by an isometry produces exactly such a compression, so monotonicity under compression has an operational interpretation. The restriction of intrinsic quantum relations to corners described by \cite{g42} recovers this operation with the correct ambient commutant.

Subspace inclusion $S\subset T$ preserves the unit and positive cones inherited from the same matrix carrier. It reduces the set of off-diagonal operators orthogonal to the confusability space to pass from $S$ to $T$. Hence every independent code for $T$ is an independent code for $S$; the same implication holds for quantum anticliques. For the latter, $PSP\subseteq PTP$ and if the larger space is scalar then the smaller is scalar. Inclusion, compression, and spatial equivalence are therefore different graph maps with different directions of capacity comparison. In this survey we always specify which of these is meant before writing an inequality.

The distinction from graph homomorphisms in the opposite, edge-space convention is particularly important. For finite matrix channels \cite{g17}, Kraus products give a homomorphism if their action carries the designated trace-free edge space into the target edge space. A more general resource-assisted homomorphism uses an auxiliary state in the same construction. Such maps support monotone SDP quantities, but not every UCP linear map on an operator system implements a graph homomorphism in that sense. Quantum-to-classical graph games use still another formalization \cite{g94}; their CPTP conditions include the source commutant and graph orthogonality constraints. In the category of quantum relations, composition is weak* closed linear span of products, and contraction to a corner preserves the right relationship with the vertex algebra. The full quantum set and function correspondence in \cite{g77} and its extension to general normal homomorphisms in \cite{g70} give a categorical interpretation: coinjective relations encode normal homomorphisms, and the unital homomorphisms correspond to quantum functions. These results do not identify arbitrary quantum channel maps with functions, since a general UCP map need not be multiplicative.

For classical graphs represented as $S_G$, the classification in \cite{g7} proves that unital complete order equivalence is already enough to recover graph isomorphism. The proof passes to the C*-envelope, which is the direct sum of full matrices determined by connected components, then compares matrix-unit systems. This strong result uses the particular form of $S_G$; a general subspace of matrices need not be a graph matrix-unit span in any basis.

Tensor products of graph systems are not classified by the nuclearity of their containing matrix algebra. Gupta--Luthra \cite[Theorem 6.1]{g100} distinguish min--max nuclearity, which for a classical graph system is equivalent to all connected components being complete, from min--ess nuclearity, which holds for every such system. The newer classification reported by Dor-On--Russell \cite[Theorem 4.2 and Section 6]{g6} concerns C*-nuclearity and a larger forbidden-subgraph class. Both are tensor-order results, not graph capacity formulas. The difference illustrates why a graph algebra's C*-nuclearity need not imply nuclearity in every operator-system tensor signature. In the contextuality-system setting Anoussis--Chatzinikolaou--Todorov \cite[Theorem 4.3]{g3} characterize when positive-operator models can be dilated to the sharp universal model: the canonical generating operators become projections in the relevant envelope. This additional condition cannot be assumed for arbitrary graph or hypergraph scenarios.

\section{Quotients, presentations and universal objects}
A concrete graph operator system is not in general an algebra. It has no intrinsic multiplication that maps two elements of $S$ back into $S$, so ordinary quotient by a two-sided ideal cannot be used without choosing an ambient algebra. There are at least three quotient operations: a quotient of an operator system by a completely positive map kernel with the associated Archimedean matrix cone; a quotient of a universal C*-algebra of marked generators; and a compression or restriction to a smaller vertex space. They differ already in finite dimensions.

Consider the path on three vertices. Its graph operator system has dimension seven, because the two off-diagonal pairs $e_{12},e_{21}$ and $e_{23},e_{32}$ are present, whereas $e_{13}$ is absent. Yet the C*-algebra generated by the system is $M_3$, since $e_{12}e_{23}=e_{13}$. An algebra quotient of $M_3$ is trivial or faithful, but compressing to the first two vertices yields $M_2$. The compression has a complete order quotient onto that image: a positive matrix lift can be chosen as the upper-left block with zero third row and column. This says nothing about a quotient of the full algebra. The example also shows why the algebra generated by a graph does not determine its coding data: $S_G$ is a proper operator system even though its generated algebra is full.

For marked events, let the abstract generators be projections $p_{v,a}$ with $\sum_a p_{v,a}=1$ at each context and specified vanishing products between contexts. The quotient of their free product C*-algebra by these equations has a representation category recording all realizations. Its canonical copies may fail to be faithful in a given representation; its finite representations need not separate its words. The distinction from the linear span of the images is significant. The RFD examples in the author's coordinate-mask work use faithful word separation and do not classify all representation-dependent theta values. In graph games a universal unital *-algebra with magic-unitary relations may be nonzero without immediate bounded positive representation; the extra structure of the graph isomorphism game is precisely what enables the biGalois argument of \cite{g67} to recover such a representation. This is not a general rule for arbitrary synchronous game algebras.

A finite cone of scalar probabilities may likewise have infinitely complicated representations. The five-projection obstruction from \cite{g19} illustrates this even for rational polynomial relations, as explained in our companion surveys. Explicitly, write $T=\sum_{j=1}^5p_j$, impose $[T,p_j]=0$ and $2T^2-10T+11I=0$. Ozawa's Appendix A.1 gives a model in $R$ with $T=(5-\sqrt3)I/2$. A finite matrix representation would restrict on a nonzero eigenspace of $T$ to five projections whose normalized ranks sum to $(5\pm\sqrt3)/2$, impossible. This obstruction concerns universal presentations and projection moments, not the feasibility of a fixed finite-dimensional graph operator system. It also shows why finite carrier bounds must be proved under stated hypotheses rather than postulated from the number of generators.

\section{Free generation, closure operations and marked event graphs}
Several natural spans arise from a list of projections $\mathcal P$. Let
\[
 S_1=\operatorname{span}_{\C}(I,\mathcal P),\qquad
 S_2=\operatorname{span}_{\C}(I,\mathcal P,\{PQ,QP:P,Q\in\mathcal P\}).
\]
Both are self-adjoint and unital; a two-context pair-product system uses only cross products rather than every pair. Let $A(\mathcal P)$ be the generated algebra and let $S_L$ be the linear span of projections in the full generated ortholattice. In finite dimension $S_L\subseteq A(\mathcal P)$ because the meet projection of two projections is a spectral projection of a polynomial in them. For example the kernel of $(I-P)+(I-Q)$ is their intersection, and finite-dimensional spectral calculus expresses its zero-eigenvalue projection as a polynomial. This argument uses the actual spectrum of a finite-dimensional matrix; it gives no fixed lattice-term expression for arbitrary projections.

In general neither $S_2$ nor $S_L$ determines the other, even as concrete subspaces on a common carrier. For the first direction take the two triples of distinct qubit Bloch axes in the marked-lattice coding calculation below. Both give $S_2=M_2$ because two nonparallel axes already generate all four linear directions of the pair-product span. Their full ortholattice spans have dimensions three and four respectively.

For the reverse direction work on $\C^3$. Take $P=|e_1\rangle\langle e_1|$, $Q=|e_2\rangle\langle e_2|$, $R=|p\rangle\langle p|$ with $p=(1,1,1)^t/\sqrt3$. Let $E_{33}=(P\vee Q)^\perp$, and let $B=(R\vee E_{33})\wedge E_{33}^\perp$, the projection on the line $\C(e_1+e_2)$. Adding $B$ to the marked seeds preserves the entire generated ortholattice, hence preserves $S_L$. But
\[
 H=i\begin{pmatrix}0&1&-1\\-1&0&1\\1&-1&0\end{pmatrix}
\]
is Hermitian, has zero diagonal and satisfies $Hp=0$. Consequently it is orthogonal in Hilbert--Schmidt pairing to each of $I,P,Q,R,PQ,QP,PR,RP,QR,RQ$ and the other products (the squares contribute no additional directions). Thus $H\in S_2^\perp$ for the original seeds. The product $PB$ after adjoining $B$ satisfies $\operatorname{Tr}(HPB)=-i/2\ne0$. Hence the expanded $S_2$ is strictly larger although $S_L$ is unchanged. The weak closure under complement and orthogonal sum, by contrast, never enlarges $S_1$; it contains $\mathcal P$, while both allowed operations are linear or affine in the identity. This distinction supplies a complete answer to the linear-span question for weak closure, independent of the cardinality of that closure. It does not answer the cardinality or exact order-detection problems.

We emphasize the role of a mark. If we forget the ordered list of PVMs, the same graph can arise from different sets of projections. If we instead forget the embedding into matrices but retain all lattice-word relations, we can lose angles, relative phases, and linear dependencies. The qubit comparison proved below identifies exactly this loss at the level of stabilized theta. Finite model classification results such as \cite{g26,g62} concern unmarked quantum adjacency graphs; they cannot substitute for a theorem about marked projection pairs. The same principle applies to graph morphisms: a morphism of unmarked operator systems cannot be assumed to preserve the outcome labels of a PVM.

\section{Products, sums, decompositions and interfaces}
For independent channels the graph is $S\otimes T$, because products of tensor Kraus operators factor. For direct sums with orthogonal carriers the graph $S\oplus T$ has independent coefficients on its summands. The complete union additionally includes every off-diagonal block. Distinguishing these operations prevents false capacity addition arguments. In particular a diagonal block system with two equal coefficient blocks is not necessarily a direct sum of independent copies. In the two-projection canonical decomposition, repeated angle blocks may carry a common matrix coefficient rather than independent coefficients, even if the ambient projections decompose orthogonally.

The elementary tensor and direct-sum laws of DSW \cite{g16}, and the asymptotic spectrum result \cite{g34}, give useful invariants of these products. Other quantities need a separate proof: the minimal output dimension and related quantities in \cite{g46} have submultiplicative rather than automatically multiplicative behavior, and the rank relaxation in \cite{g60} is submultiplicative. Quantum chromatic parameters in \cite{g97} use distinct products of trace-free systems, sometimes defined relative to a chosen basis. Their analogue of Cartesian-product coloring has a lower bound and matching upper bound under basis conditions. The corresponding categorical-product upper bound is unconditional for the stated parameter, but an equality is not a consequence. Nor does the failure of the ordinary Hedetniemi conjecture imply identical behavior of every quantum generalization.

A particularly clean operation on a bipartite channel graph is taking the span of Kraus operators $K\subset B(H_{in},H_{out})$, rather than the confusability graph $K^*K$. This span determines some feedback-assisted and no-signalling-assisted capacities \cite{g18,g82}. The feedback interpretation is proved specifically in \cite{g82}, where the minimum entanglement-assisted capacity over compatible channel supports is studied in the feedback setting. The data $K^*K$ forget the codomain and may identify channels with different bipartite behavior. One therefore needs a typed operation before applying the direct-sum law to a graph of models.

For a tree of algebras with a shared edge subalgebra one can amalgamate along a faithful model under suitable local state hypotheses; the operator-system span embedded in the resulting space may retain multiple cross-context choices. The rank or dimension of an interface alone does not control them. The author's earlier weak-embedding construction emphasizes exact literal identification along the interface. By contrast, an amalgamation preserving only scalar order could identify a larger or smaller subspace of operators. The Morita equivalence theory of \cite{g10} identifies full common pullbacks under irreducibility and gives invariance of several coding parameters. The fullness requirement and the simultaneous equivalence of the vertex algebras are nontrivial hypotheses; arbitrary gluing does not give such equivalence.

\section{Representation, symmetry and classification}
A quantum permutation of $n$ points is described by an $n\times n$ magic unitary, with projection entries summing to one in every row and column. Adding the relation $uA=Au$ for a graph adjacency matrix produces its quantum automorphism algebra. The abelian quotient is the classical automorphism group; if the whole algebra is commutative then no quantum symmetry is gained. Banica--Bichon--Chenevier \cite{g64} use cyclotomic numbers to establish this rigidity for sufficiently large prime-order circulant graphs of fixed type. Banica--Bichon \cite{g65} employ eigenspaces and graph-product decompositions to classify many small vertex-transitive examples. These arguments differ from ordinary spectral classification: an intertwiner of the adjacency alone need not preserve coefficient products defining the magic unitary.

The formulation by quantum permutation groups also has a useful orbit relation. The Haar state on a quantum permutation group has pair coefficients fixed by the sizes of orbitals; in \cite{g98} the orbit criterion for connected graphs gives a quantum-isomorphism test in terms of the group of their disjoint union. The orbitals form a coherent algebra. This leads to comparison with the matrix-algebra characterizations of SDP-relaxed graph isomorphism in \cite{g99}. Coherent algebra equivalence is weaker than quantum isomorphism: the Shrikhande and rook graphs illustrate the difference between doubly nonnegative feasibility and the completely positive semidefinite constraints representing quantum strategies. The latter cannot simply be replaced with conventional SDP feasibility.

The graph isomorphism game of \cite{g52} uses edge and nonedge preservation of a pair of vertices; perfect strategies can be described by noncommuting projection arrays. Non-signalling isomorphism is fractional isomorphism, while exact finite quantum and commuting quantum isomorphism differ. The paper \cite{g39} characterizes commuting quantum isomorphism by equality of homomorphism counts from planar graphs, using categories of labeled planar diagrams and intertwiners. This is a substantial positive characterization, but not a bounded finite list of planar graphs for all inputs: the related decision problem is undecidable. It is necessary to distinguish this result from complete-order isomorphism of $S_G$, which recovers ordinary graph isomorphism by \cite{g7}.

One powerful method of constructing quantum symmetries uses solution groups. Roberson--Schmidt \cite{g53} encode the group algebra of a binary constraint system into a graph isomorphism algebra, then decolor the graph while retaining the desired symmetry. This yields examples of finite quantum automorphism groups and of quantum-isomorphic pairs whose individual symmetries are classical. The biGalois analysis of \cite{g67} gives a robust categorical formulation: a nonzero isomorphism object yields a faithful invariant state and monoidal equivalence of quantum automorphism groups. The equality of abstract groups or equivalence of their representations alone is insufficient; the equivalence must carry the adjacency structure as well. Compare the specifically Morita-theoretic classification in \cite{g25}, where finite cocycle data and coisotropic stabilizers give conditions on quantum-isomorphic graphs; these are not the same Morita equivalences as \cite{g10}.

A different route to examples and classification proceeds from the ambient matrix algebra itself. For tracial quantum graphs on $M_2$, \cite{g13,g26} identify four classes of reflexive undirected graphs. The Lie-algebra viewpoint identifies real traceless self-adjoint subspaces up to rotations; the adjacency viewpoint solves the coordinate Schur-idempotent equations, including a nontracial variation. These are unmarked results, not classifications of all marked PVM data. For $M_3$ the 2026 work \cite{g62} gives classification under vertex transitivity. Its cubic panoramic invariant records more than ordinary dimension, and in the four-dimensional vertex-transitive case one isomorphism type remains. We do not extrapolate this to all $M_3$ systems. The generic rigidity theorem of \cite{g61} supplies a complementary, probabilistic statement for matrix operator systems in an explicit range of dimensions; Zariski openness plus a concrete induction establishes generic triviality, not an exhaustive exceptional classification.

Quantum graphs may also be realized with prescribed finite quantum group symmetry. The quantum Frucht theorem of \cite{g36} combines a finite family of Cayley graphs; a distinguishing auxiliary graph removes extraneous actions. Discrete quantum Cayley graphs \cite{g69} give a group-combinatorial construction depending on a generating projection, with bi-Lipschitz equivalence across choices. Quantum Mycielski constructions \cite{g88,g89} enlarge a graph by repeated copies and a new distinguished vertex. State rescaling preserves the adjacency axioms, and clique sizes in the stated sense remain fixed; quantum chromatic number need not grow. The twin-free hypothesis controls the automorphism subgroup fixing the added vertex and chosen partition. These examples show that the algebra of graph constructions has genuinely different behavior from the classical analogue.

Chromatic number provides a different classification axis. Cameron et al. \cite[Propositions 2--7]{g55} establish the basic bounds by restriction and tensor composition of finite quantum colourings; the rank-one special case is constrained by orthogonal representations. Scarpa--Severini \cite[Theorem 2]{g57} exhibit a separation of orthogonal rank and rank-one quantum chromatic number using a Kochen--Specker set. The stronger unrestricted separation of Man\v{c}inska--Roberson \cite[Theorem 1 and Corollary 1]{g93} uses a finite graph with a 3-dimensional orthogonal representation but no quantum 3-colouring, via projection equations rather than classical colouring alone. Wocjan--Elphick \cite[Theorem 1]{g74} derive spectral lower bounds by pinching amplified adjacency matrices. Ganesan \cite[Theorem 4.12]{g92} extends the spectral approach to quantum adjacency graphs: with positive and negative inertia $n_+,n_-$ in the irreflexive case, the lower bound $1+\max(n_+/n_-,n_-/n_+)$ arises from unitary twirling associated with projections of a quantum coloring. This applies to the specified adjacency model, not to every definition of graph chromatic number.

A separate issue is connectedness. For quantum adjacency graphs Courtney--Ganesan--Wasilewski \cite[Theorems 4.12 and related propositions]{g43} relate irreducibility, absence of a disconnected quotient, and spectral properties of the Laplacian. The associated edge span generates the relevant full operator algebra under connectivity assumptions, and bipartiteness can be detected through extremal eigenvalues. This is not a criterion that equality of generated algebras implies equality of graph operator systems. Indeed, as the path example demonstrated, graph systems associated to many different connected graphs generate the same matrix algebra.

\section{Normality, categorical correspondences and associated algebras}
In the infinite-dimensional relation formulation a quantum graph is weak* closed by definition. Norm closure of a span and weak* closure are not interchangeable. The weak* condition allows composition of relations as the closed span of products; when passing to normal maps one must specify which continuity and bimodule hypotheses enter. Daws' normal-homomorphism characterization \cite{g70} constructs a supported corner by means of a weak*-closed Hilbert module, then finds the normal *-homomorphism into that corner. This is a fundamentally different type of representation theorem from finite-dimensional graph envelopes or finite carrier realizations.

Two other types of associated algebra deserve emphasis. A directed classical graph defines a graph C*-algebra with vertex projections and edge partial isometries satisfying the Cuntz--Krieger relations. This should not be confused with $C^*(S_G)$, which in a finite connected graph is simply a full matrix algebra. The graph symmetry result \cite{g68} uses prescribed left and right actions on the vertex and edge generators; positivity of the relations forces the corresponding adjacency constraints on the magic unitary. It concerns those symmetries, not all automorphisms of the resulting C*-algebra.

A quantum graph with a finite-dimensional C*-vertex algebra gives a quantum edge correspondence. Brannan and collaborators \cite{g41} construct a localized quantum Cuntz--Krieger algebra from this correspondence and the associated covariant Toeplitz representation. Its precise relation to the unlocalized universal algebra involves a quotient by the additional local relations. For graphs on a matrix algebra, the simplicity theorem of \cite{g37} identifies an explicit rank-one exception using Morita equivalence and the dimension of the Kraus coefficient space. The categorical finite-index subfactor model \cite{g40} expands this perspective to bimodules and quantum Fourier transform. Common to these theorems is the use of additional algebraic operations; the linear graph by itself must first be placed in a specified category before such algebras can be compared.

\section{Equality, classification algorithms, and finite certification}
At fixed dimension $d$, a basis of an operator system with algebraic matrix entries makes many graph tests decidable by real quantifier elimination. For instance a rank-$k$ anticlique is an orthogonal projection $P$ satisfying
\[
 P^*=P=P^2,\quad \operatorname{Tr}P=k,
 \quad PH_iP=c_iP\quad(1\le i\le m),
\]
where $(H_i)$ is a Hermitian basis of the graph. These are polynomial equations in real and imaginary coordinates of $P$ and real $c_i$. The existence problem is semialgebraic. A full quantum clique has $\dim PSP=k^2$, testable by the rank of the matrix of vectorized compressions, together with the same projection equations. Nonvanishing of a suitable minor expresses this rank. The fixed-dimension unitary equivalence of two graph subspaces is likewise polynomial: one imposes $U^*U=UU^*=I$ and equality of two spans via coefficient variables. These are elementary exact methods, not practical polynomial-time complexity bounds.

The stabilized theta SDP allows rational/algebraic threshold decisions at fixed dimension via polynomial feasibility; with numerical algorithms a certified upper/lower interval may be more efficient. Exact comparison of two algebraic-data optima can be made by quantifier elimination because each feasible positive matrix and scalar constraint is semialgebraic and the optima are attained in the finite formulation. One must distinguish this from a search over channels of unbounded output dimension or an asymptotic tensor regularization. Even in the classical case a computable sequence of upper bounds converging to Shannon capacity is precisely the missing ingredient identified in \cite{g85}. A lower-bound sequence obtained by taking increasing finite powers is not a stopping criterion. For the noncommutative graph spectrum, \cite{g34} provides an infimum over multiplicative monotones, not an effective enumeration of sufficiently sharp bounds. Vrana's extension theory \cite{g84} further distinguishes individual spectral monotones by their values on identity-channel graphs. An extension exponent that gives a useful quantum-capacity estimate can be poor for classical capacity of the same graph.

The problem of decidability is more delicate for graph-coloring games with unbounded entangled dimension. An SDP hierarchy over moments has a mathematically sound limit for certain commuting correlation models. But the finite-size threshold of \cite{g56} follows from a compactness argument at fixed number of vertices; it is not a computable uniform convergence modulus. The reduction of binary constraint system games to isomorphism games \cite{g52} and the exact graph coloring reduction \cite{g73} show why one cannot infer such a global algorithm. In \cite{g71}, the corresponding approximate 3-coloring problem has fixed-gap undecidability in the indicated synchronous correlation classes. These results pertain to precise models of projection-valued game strategies, not every question about a concrete system given as finite matrices. The rational five-projection obstruction above is a distinct barrier to exact finite witness existence. We therefore distinguish (i) fixed ambient matrix size (ii) arbitrary finite size (iii) approximate limits (iv) commuting or normal models, and (v) tensor-regularized scalar invariants.

There are two further cautions. First, the Slofstra solution-group construction \cite[Theorems 1.2--1.3]{g22} treats different models of perfect strategies and gives nonclosure and undecidability phenomena, not a decision procedure for projections of prescribed dimension. Second, the noncomputability theorem of Goldbring--Hart \cite[Corollary 3.9]{g15} concerns the continuous universal theory of the hyperfinite factor. It excludes broad algorithmic approximations in that language but does not settle every graph parameter. The automaton proposal of Meiburg \cite[Theorems 12--13]{g81} gives a noteworthy intermediate construction: a unitary automaton capacity is squeezed between reversible finite automaton growth and Shannon capacity. Its proposed upper-bound convergence would need an additional game-specific equality between tensor and commuting values. That condition remains a separate hypothesis, not a consequence of known semidefinite hierarchy convergence.

\section{States on graphs and state-dependent geometry}
The ordered vector space $S_{sa}$ is equipped with the order inherited from $M_d$. A state is a positive complex-linear functional $\varphi$ with $\varphi(I)=1$. In finite dimensions each state extends to a density-matrix state on the ambient matrix algebra by positive extension, but this extension is generally not unique. If $S=M_d$ the extension is unique and tomography determines the density matrix. If $S=D_d$, only the diagonal probabilities are determined. This elementary distinction is an important motivation for studying matrix-order structure rather than just graph support.

A graph can instead be equipped with a distinguished faithful state on its vertex algebra. This state determines a GNS inner product and the adjoint of multiplication, so even identical algebraic matrices may define different adjacency data under different weights. The nontracial graph descriptions in \cite{g13,g26,g40,g44} require care. For example if $M=M_n$ and $\psi(x)=\operatorname{Tr}(Dx)$ for positive invertible density matrix $D$, the GNS inner product is weighted by $D$. A matrix unit orthonormal basis is rescaled by square roots of weights. Ordinary Hilbert--Schmidt orthogonality and orthogonality for this state then differ. This is the analytic reason that a graph theory using an arbitrary faithful state cannot simply reuse every stabilized-theta formula based on ordinary unnormalized trace.

The scalar graph state also differs from a tracial state on a universal game algebra. Synchronous games encode joint correlations by trace values of products of projections; for appropriate imitation games, commuting strategies admit the trace representation by \cite{g9}. Quantum graph homomorphism relations can be expressed through states on tensor products of universal systems \cite{g2,g5}. More elaborate concurrent and mirror games require matrix-valued correlations; \cite{g95} gives an amenable-trace characterization for its classical-to-quantum output mirror setting, and does not assert it in every concurrent-game setting. These distinctions matter for any attempt to reconstruct a graph from measured probabilities.

\section{Probability, exclusivity and correlation sets}
For finitely many labeled events let $p_i=\varphi(P_i)$. An exclusivity graph with edges for orthogonal events gives $p_i+p_j\le1$ on each edge, and more generally $\sum_{i\in C}p_i\le1$ for cliques. The classical stable-set polytope is the convex hull of $0$--$1$ assignments satisfying exclusivity. The quantum theta body can be represented by a positive Gram matrix $X$ with $X_{00}=1$, $X_{ii}=X_{0i}$ and $X_{ij}=0$ along edges, after choosing real conventions. In the vector representation write $x_0$ for a unit handle and $x_i=P_ix_0$. Then $\langle x_0,x_i\rangle=\|x_i\|^2$ and orthogonal projections on adjacent events yield orthogonal vectors; conversely if these Gram constraints hold, use the projection onto each nonzero $x_i$. Zero vectors correspond to zero probability. This identifies the graph-level quantum probability set with the theta body when no additional normalization or locality constraints are imposed. The weighted inequality result of \cite{g49} uses precisely this mechanism; for a particular Bell scenario, extra structure may prevent theta attainment. The graph associated to a complete context is a clique, but the requirement that its projections sum to identity is stronger than the graph clique inequality.

The relation between probabilities and representation types is also illustrated by the nonclosure results \cite{g14,g19,g20}. A sequence of finite-dimensional tracial representations with increasing dimensions may converge in its marginal and pair moments to a point not realizable in any finite-dimensional tracial algebra. An irrational sum-of-projections target is a concrete witness; the hyperfinite factor realizes interior scalar targets by Ozawa's theorem, so the example does not distinguish $R$ from $R^\omega$. In the binary synchronous theory, the recent \cite{g21} study explicitly relates closure of the matrix moment set to ultrapower projection data and claims sharper small-question separation bounds; these claims are recorded as preprint results, not independently reproved here. One cannot infer from these moment results a failure of compactness for every fixed carrier graph, which is finite-dimensional.

Marked single-event probabilities may fail to determine even the coding value of the marked lattice-word span when all zero patterns are known. Equip both qubit triples in the coding example below with the maximally mixed state $I/2$. Each of their six labeled ray outcomes has probability $1/2$, and their orthogonality tables coincide, but their full lattice-word spans have different stabilized theta. This example concerns the single-event probabilities, not the entire table of transition probabilities or higher moments. Conversely a fixed concrete graph need not determine probabilities without fixing a state: on the diagonal ray PVM $\{P,I-P\}$, the density matrices $P$ and $I/2$ give probabilities $1$ and $1/2$ for the same labeled $P$, with the graph unchanged. In a qubit, a Bloch angle changes a pair projection's transition probability without changing its rank. The more refined question asks which finite sets of probabilities determine graph invariants up to known symmetries. A robust self-testing result of \cite{g78} shows how uniqueness of an optimal theta Gram matrix plus quantitative semidefinite error bounds can prove stability of an intended realization. Its hypotheses include a dual slack with a specified nullspace condition and nonzero handle overlaps. Such a theorem is stronger than merely attaining an optimum, and its assumptions cannot be dropped for arbitrary graphs.

\section{Measurement, projection compressions and error correction}
A finite measurement with operators $A_i$ is a POVM if $A_i\ge0$ and $\sum_iA_i=I$; it is a PVM when all $A_i$ are projections. A projective measurement channel $\rho\mapsto\sum_iP_i\rho P_i$ has graph equal to $\operatorname{span}(P_i)$ because $P_iP_j=\delta_{ij}P_i$. Its quantum anticliques are precisely subspaces on which each outcome probability is scalar. If one outcome has rank $k$, any $k$-dimensional subspace of its range satisfies the condition. A more general graph need not be generated by commuting projections.

The basic error-correction condition on a rank-$k$ code projection $P$ is $PE_i^*E_jP=c_{ij}P$ for every pair of noise operators, equivalently $PSP=\C P$. This is the noncommutative clique/anticlique terminology used by Weaver; the full compression $PSP=M_k$ is a different notion, not the same as finding $k$ mutually confusable messages. The numerical-range approach \cite{g75,g76,g79,g80} addresses scalar compressions particularly effectively for an operator system of Hermitian dimension at most three. Write such a system as $\operatorname{span}(I,A,A^*)$. A rank-$k$ anticlique exists exactly when
\[
 \Lambda_k(A)=\{\lambda\in\C:PAP=\lambda P,\ P=P^*=P^2,\ \operatorname{rank}P=k\}
\]
is nonempty. Li--Sze \cite{g79} prove this set is the intersection of halfplanes specified by $\lambda_k(\operatorname{Re}(e^{it}A))$ with eigenvalues in decreasing order. The proof uses matrix canonical forms to construct actual isotropic subspaces; convexity is a consequence. Li--Poon--Sze \cite{g80} prove a sharp dimension threshold $d\ge3k-2$: for any three halfplanes the span of the three spectral tails of dimension at least $d-k+1$ has common intersection of dimension at least $d-3k+3\ge1$. A vector in the intersection gives a point meeting the three constraints; Helly's theorem in the plane yields the conclusion. Below the threshold a diagonal matrix with the three cube roots of unity repeated $k-1$ times has incompatible halfplanes. Compressing to any smaller carrier preserves the failure. This proof illustrates a sharp general compression guarantee, not just a finite experiment.

For a unitary matrix, earlier work \cite{g75,g76} gives explicit spectral chord and triangle constructions of code subspaces for noise with two unitary generators. The higher-rank normal polygon results \cite{g90} go in the converse direction: they classify minimal spectral carrier dimensions for a prescribed convex polygon of scalar compression values. Perturbation theory \cite{g91} shows that finite rank compression sets can be recovered by intersecting lower-rank ranges after perturbing by bounded rank matrices, with an infinite-dimensional normal extension but a nonnormal counterexample. These tools are exact for one complex operator; arbitrary families with more independent Hermitian directions require joint numerical ranges and no general reduction to a planar Helly argument is justified.

Concrete infinite/finitary measurement models supply additional examples. The covariant POVM construction of \cite{g59} uses a Naimark sharp dilation and a unitary action, so the operator graph can describe a family of possible disturbances rather than a unique channel. The coherent-state example \cite{g58} has a residual spectral subspace orthogonal to the coherent orbit, which hence supports an anticlique. The reducible Weyl representation model \cite{g29} yields anticliques by averaging and Bell-type orthogonal projections. In contrast, the Pauli stabilizer result \cite{g30} shows that no restricted Ramsey theorem can guarantee a stabilizer-code clique or anticlique in every such channel: a maximal stabilizer span yields a counterexample. This does not refute the general quantum Ramsey theorem, because its projection range is not required to be a stabilizer code.

The infinite-dimensional correction theory of B\'eny--Kempf--Kribs \cite[Proposition 4.1 and Section 4]{g11} considers entire observable algebras and simultaneous recovery of effects. A recovered POVM can be compressed or extended using the same recovery channel under the specified hypotheses. This differs from merely obtaining one scalar compression on a finite-dimensional code. In particular individual observables that admit distinct recovery procedures need not form a jointly recoverable operator system. This distinction helps locate the precise gap between pointwise event restoration and joint channel recovery.

\section{Composition and resource-sensitive graph morphisms}
Composition of physical channels is composition of completely positive trace-preserving maps. A pair of successive channels with Kraus families $E_i,F_j$ has composite Kraus family $F_jE_i$. Its graph is the span of $E_i^*F_j^*F_kE_l$. It is not determined merely by the two graphs as abstract operator systems because the maps identify the first output space with the second input space and retain the individual Kraus operators. A bipartite operator span provides additional information. When the channels instead act independently, the tensor product of graph systems is exact. This difference between sequential composition and parallel product is crucial when importing graph formulas into a theory of quantum circuits.

The homomorphism results of \cite{g17} exploit the graph of the source and target while encoding an actual channel witness, possibly with entanglement. An orthogonal array of operators satisfies the graph constraints under compression by each Kraus pair, and composing witnesses follows the same tensor-and-product calculation. Entangled resources may alter which equivalences and monotone quantities apply. For the classical graph homomorphism game, finite projection representations implement graph maps and theta of the complement is monotone \cite{g38}; the proofs use vectorized projections and a spherical representation of the target. For quantum hypergraph games, the strategy-type-dependent composition in \cite{g8} preserves the zero pattern and nonsignalling conditions of the appropriate correlations, giving distinct quasiorders. No general conversion between these arrows and graph operator-system UCP maps is guaranteed.

One can organize finite quantum sets and quantum functions in a dagger 2-category \cite{g1}; composition is typed, and intertwiners give 2-morphisms. A categorical quantum isomorphism can identify graphs which are far from isomorphic as concrete matrix-subspace models, sometimes even with different vertex algebras. The biGalois and gauge concepts in \cite{g67} provide a representation theoretic explanation, not a spatial equality of the two subsets of matrices. For normal algebras the quantum relation equivalence of \cite{g70} is a useful extension of the contravariant quantum set dictionary \cite{g77}, with weak* closure and normality explicitly retained.

For a finite graph of quantum contexts, the relation between composition and local gluing is especially delicate. The separately reviewed unpublished binary-Pauli-chart result \cite{frt24} (Theorems 2.2, 3.2 and 4.2--4.3) gives a precise distinction for finite graphs of binary Pauli edge charts: the operator-system layer asks for local complete-order embeddings, with nonsharp images permitted, and is characterized by edge-wise semidefinite witnesses, while the concrete *-algebra layer imposes one global Gram constraint. This does not assert an analogous characterization for arbitrary operator-system diagrams. This is about the interface graph, not a direct formula for the stabilized theta of the assembled confusability graph. A natural research problem is to characterize when the theta dual witnesses of different blocks extend to a global positive matrix respecting the chosen interface identifications. Exact feasibility is testable for fixed carrier; an invariant or dimension bound derived from the overlap data would be substantially stronger.
A broader finite-matrix result in the separately verified private companion \cite{frt24b}, Theorem 3.1, removes the binary-Pauli hypothesis for the complete-order layer when each local operator system $S_i$ is concretely contained in $M_{d_i}$. The common interfaces have specified unital complete-order embeddings. For each $j$, ask for UCP maps $\phi_i^j:M_{d_i}\to M_{d_j}$ agreeing on every interface and with $\phi_j^j|_{S_j}=\mathrm{id}_{S_j}$. Equivalently, their Choi matrices $C_i^j=[C_{i,ab}^j]\succeq0$ satisfy $\sum_a C_{i,aa}^j=I_{d_j}$ and the indicated linear equalities. If a common UCO realization exists in $B(H)$, extend the inverse map on its $j$th embedded subsystem to $B(H)$ by Arveson extension, compose with each local embedding, and extend to each full local matrix algebra. This yields the test witnesses. Conversely the direct sum $s\mapsto\bigoplus_j\phi_i^j(s)$ gives a common UCO realization with the $i$th coordinate a UCP left inverse. Its dimension is at most $\sum_j d_j$. This is a finite Choi semidefinite feasibility criterion only for the complete-order layer, permitting nonsharp images; it does not decide faithful common sharp representations, or compute their coding theta.

The difference is already strict on one cycle for general local group algebras \cite[Theorem 7.1 and Section 7.1]{frt24b}. Let $V=\langle x,a\mid x^2=a^2=1,xa=ax\rangle\cong C_2^2$ be one interface, the other two generated by $y$ and $z$ of order two. Take local groups $V\rtimes\langle y\rangle$ and $V\rtimes\langle z\rangle$ with actions $T_y(x)=xa,T_y(a)=a$ and $T_z(x)=x,T_z(a)=ax$, and third group $\langle y,z\rangle\cong C_2^2$. Their orders are $8,8,4$. In each chart the incident subgroups have trivial intersection. A common complete-order model has one regular-representation coordinate per chart; each other chart maps to its shared subgroup by the canonical group-algebra conditional expectation, or to scalars by the canonical trace when disjoint. Restriction to every other shared subgroup reduces to trace because the incident subgroups intersect trivially. The own-coordinate inverse guarantees complete-order reflection and comparing two own coordinates gives the exact designated intersections. The total dimension is $20$. In a faithful sharp representation the third chart would force $y,z$ to commute, hence their conjugation actions on $V$ to commute. But $T_yT_z(x)=xa$ and $T_zT_y(x)=a$, forcing $x=1$ and killing the nonzero marked projection $(1-x)/2$. Thus no faithful common sharp representation exists in any dimension, while the common complete-order model maps that mark to $I/2$ in the third coordinate and retains its nonzero original projection in its own coordinate. The qualitative weak Boolean marks have a faithful weak tensor-product Hilbert realization in dimension $16$ (not the same as a faithful sharp realization of all local multiplication relations). This refutes the general simple-cycle equivalence of the two stronger layers; it neither changes the binary-Pauli theorem's scope nor resolves the general weak OMP Hilbert embedding questions. It supplies a new interface comparison, not a coding formula for stabilized theta.

\section{Quantum information applications and asymptotic separation}
We first distinguish four operational quantities: unassisted classical zero-error capacity, entanglement-assisted classical zero-error capacity, no-signalling-assisted capacity, and quantum zero-error capacity. A finite matrix graph gives a one-shot independence condition for unassisted classical messages and a scalar-compression condition for quantum codes. The graph $S$ and its complement are also used to express entanglement-assisted codes, but this does not identify quantum and classical messages. For a bipartite operator span $K$, feedback and no-signalling variants may depend on $K$ rather than $K^*K$. Consequently a numerical comparison between two different capacity conventions is not a theorem about one fixed coding problem.

A central historical development was the discovery that entanglement can enhance even classical zero-error communication. Beigi \cite{g45} proved a theta upper bound from the finite entangled protocol, while Cubitt--Leung--Matthews--Winter \cite{g50,g51} construct a graph from a Kochen--Specker basis set: a classical independence transversal would contradict the basis property, whereas an entangled measurement realizes distinct receiver outcomes. Leung and collaborators \cite{g47} give an asymptotic separation using a symplectic graph, where the unassisted upper bound is a finite-field fitting matrix rank and a partition into equal cliques with an orthogonal representation constructs an entangled protocol. These witnesses show more than a one-shot advantage. In quantum channels the gap between stabilized theta and entanglement-assisted classical zero-error capacity is established by Wang--Duan \cite{g28} for a qutrit family. Their matched SDPs show that equality with theta cannot be a general conjecture for all noncommutative graphs.

Superactivation demonstrates that even exact zero capacity need not behave additively. For a bipartite subspace whose tensor powers have no product vector in the orthogonal complement, the associated classical zero-error code condition can fail for every number of uses. Cubitt--Chen--Harrow \cite{g86} construct paired complementary spaces fulfilling this condition together with positivity and symmetry requirements that permit channel realizations. Their proof uses a measure-zero family of failures at every fixed tensor power and a nonzero probability of satisfying the positivity constraints. Cubitt--Smith \cite{g48} add an orthogonality condition for superposed joint inputs, ensuring a quantum subspace code for the product rather than merely two distinguishable classical inputs. The pairing of spaces is the actual mechanism; it is not a consequence of tensor monotonicity of theta. Lower-dimensional behavior and activation by a noiseless auxiliary channel are investigated in \cite{g27}. A striking further theorem is Shirokov's finite-block obstruction \cite{g83}: for every fixed block length there can be a channel with zero quantum capacity at that block length but positive capacity at a larger block length. The proof perturbs a maximal commutative graph while controlling the compression gap. Conversely \cite{g87} gives classes where superactivation of vanishing quantum capacity is impossible, for example a MASA-containing finite graph paired with arbitrary other channels of zero capacity. Such structure-specific exclusions are meaningful even though the unrestricted behavior is complicated.

The comparison with unbounded quantum computation must also preserve the problem's input representation. The approximate clique problem of \cite{g96} uses a circuit describing the channel and a gap between output-overlap thresholds. The QMA(2)-completeness proof uses an entanglement-breaking/partial-trace mixture to enforce near product structure of witnesses. A restriction of the channel family produces a QMA-complete version; neither result settles whether these complexity classes are distinct. These are not the same as deciding whether the explicit matrix compression $PSP$ is full. For explicit algebraic entries and fixed carrier, the latter is a semialgebraic question as above. It is important that matrix size may be exponential in a circuit description. The graph-based framework helps expose which data are succinct and which are operational; it does not establish a general quantum complexity lower bound by comparing two numerical invariants.

The noncommutative optimization examples in \cite{g71,g72,g73} emphasize another boundary. The binary noncommutative Max-Cut relaxation is exact using a Clifford construction from a Gram matrix. For three colors, the approximate rounding results of Culf--Mousavi--Spirig use relative unitary spectral distributions and obtain a specified approximation factor, while Harris' gap result establishes the noncomputability of a sufficiently demanding fixed promise gap. This is no contradiction: a constant-factor approximation guarantee need not be strong enough to resolve that promise. A future classification of graph invariants must state the approximation accuracy and resource model rather than treating all semidefinite relaxations as exact.

\section{Ramsey, Tur\'an, rank and convex-corner theory}
The compression question $PSP=\C P$ and its full-compression counterpart $PSP=M_k$ motivate genuine noncommutative extremal problems. Weaver's Ramsey theorem \cite{g31} proves that sufficiently large matrix systems contain either a quantum $k$-clique or $k$-anticlique, using successive orthogonal vectors with control of their generated graph images. This proves a finite threshold, but the stated bound is large. The associated Tur\'an problem \cite{g32} asks for thresholds in the linear dimension of the system. This is a different variable from the dimension of the carrier and from the number of graph vertices in a classical support graph. Sharp bounds at small clique size may be extracted from higher-rank range theory: every system with $dim S\le3$ has a $k$-anticlique if $d\ge3k-2$, as just proved. Allen--Kornell \cite{g24} obtain the exact quantum Ramsey numbers $QR(2,k)=3k-2$ and the indicated Tur\'an regime, combining this theorem with Weaver's rank-two full-compression results. We distinguish the threshold for a rank-two clique or rank-$k$ anticlique from thresholds with those two ranks exchanged.

A very recent preprint \cite{g33} claims the general upper quantum Tur\'an number in a broad dimension range, via incidence stratification, regular pairs and an annihilation-space dimension estimate. We report this as the authors' claimed formula, not as a theorem independently established by this survey. This status distinction is particularly appropriate for a result whose proof depends on rank strata and differential dimension arguments, since a numerical check of small matrices cannot settle the required universal estimate. Its relation to the other Tur\'an direction and exact Ramsey numbers is a separate question; no global classification follows from one extremal formula.

The convex-corner program of Boreland--Todorov--Winter \cite{g4,g63} studies higher-level analogues of stable-set polytopes: closed hereditary subsets of the positive cone and their trace anti-blockers. The anti-blocker of a convex corner $K$ consists of positive matrices $B$ with $\operatorname{Tr}(AB)\le1$ for every $A\in K$. Abelian, clique and full projection corners differ. Their sandwich inequalities arise from trace pairings between projections satisfying opposing graph compatibility, rather than from any identification of scalar graphs with matrix graphs. These results explain how distinct noncommutative analogues of classical theta can improve the unassisted capacity bound and why the inclusion directions must be tracked.

Similarly the Haemers approach minimizes the rank of a block matrix with graph-constrained entries. In \cite{g60}, an independent set supplies a diagonal nonzero minor of that matrix, so the rank bounds its size; submultiplicativity then bounds unassisted capacity. The tracial analogue for classical graphs \cite{g54} replaces dimension with traces of projections and uses support-corner normalization to prove multiplicativity. Finite-dimensional models recover the fractional version under the stated assumptions. This illustrates a useful template for the rank-table questions in this manuscript: an upper bound arising from a rank relaxation need not equal an SDP theta value, but it may expose the correct structural invariant. In particular noncommutative extensions of classical graph parameters can be nonunique even when multiplicativity and additivity are imposed \cite{g84}.

\section{A comparison of established and unresolved mathematical boundaries}
\begin{center}\small
\begin{tabular}{p{.27\linewidth}p{.32\linewidth}p{.32\linewidth}}
\toprule
Question & Established mechanism & Remaining limitation\\
\midrule
Finite graph classification & Complete-order recovery of classical graphs; matrix qubit graphs classified & Arbitrary marked pairs, higher-dimensional systems\\
Projection compression & Matrix QE; sharp threshold for one complex matrix; general Ramsey bound & Sharp thresholds for larger systems, joint compression\\
Classical-to-quantum maps & Classical graph games, magic unitaries, trace representation & Finite versus approximate witnesses; unbounded dimensions\\
Composition & Tensor/direct-sum laws; Morita equivalence under fullness & Shared-block identifications; unequal coefficients\\
Capacity & DSW SDP, rank bounds, spectral duality, explicit gaps & Exact computation of general regularized capacities\\
Probability & Graph theta body and contextuality bound & Normalization and tensor locality; marked reconstruction\\
\bottomrule
\end{tabular}
\end{center}
A recurring theme is the noncommutativity of the passage from models to invariants. It is legitimate to forget structure only after establishing preservation of the invariant of interest. Complete order equivalence of abstract systems may be insufficient to recover their concrete embeddings, and even equality of the algebras they generate does not guarantee identical capacity. Conversely, a graph parameter that distinguishes two embeddings proves information loss under a reduct but does not necessarily determine which more refined structure restores uniqueness. The next section gives a precise finite test of this issue for pair-product spans, preserving the earlier elementary proofs.

\section{Explicit finite test problems and the boundary of rank invariants}
The preceding comparisons identify a useful distinction between an invariant of an abstract graph and an invariant of a family of marked matrix representations. It is possible to test some of these questions by a complete finite algebraic procedure rather than by sampling. We record two such reductions, in order to make the higher-dimensional questions below precise.

\subsection{The binary pair problem in dimension four}
For two projections $P,Q$ on a finite-dimensional complex Hilbert space, the finite version of Halmos's two-subspace normal form \cite[Theorem 2]{halmos} separates common eigenspaces from the orthogonal generic two-dimensional blocks. On a generic block in a suitable orthonormal basis the matrices have the form
\[
 P_i=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
 Q_i=\begin{pmatrix}
 a_i&\sqrt{a_i(1-a_i)}\\
 \sqrt{a_i(1-a_i)}&1-a_i
 \end{pmatrix}\quad (0<a_i<1).
\]
One construction of this form is to diagonalize the compression $PQP$ on $PH$. For a unit vector $v$ of eigenvalue $a\in(0,1)$, the vector $(I-P)Qv/\sqrt{a(1-a)}$ is unit and lies in the complementary slice. Orthogonal eigenvectors give orthogonal complementary vectors, since $Q^2=Q$. The span of each resulting pair is invariant under $P,Q$. The eigenvalues 0 and 1 give common eigenspaces, and the remaining orthogonal complement is handled by $Q$ on $P^\perp H$. Thus repeated eigenvalues contribute multiple identical blocks. This is a simultaneous unitary normal form of the binary pair, not a normal form for the space generated by arbitrary many PVMs.

Consider exactly two generic blocks, with no common eigenspaces. Each outcome has rank two and every cross product of a binary outcome with an outcome of the other partition has rank two. The rank table therefore does not distinguish any pair $(a_1,a_2)$ in $(0,1)^2$. If $a_1=a_2$, the pair-product span is unitarily equivalent to $M_2\otimes \C I_2$: the four products of two binary rank-one PVMs span the full $M_2$, with identical coefficients on both blocks. DSW multiplicativity therefore gives $\widetilde\vartheta=4$.

If $a_1\ne a_2$, the structure of the space changes. Since $Q-PQ-QP=(I-P)-\bigoplus_i a_i I_2$, the pair-product span contains the two individual block identities. The off-diagonal coefficients and diagonal contrasts are then coupled. A five-element basis, obtained directly from the original generators, is
\[
 I_2\oplus0,\quad 0\oplus I_2,\quad Z\oplus Z,\quad
 (2a_1-1)Z\oplus(2a_2-1)Z+2(b_1X\oplus b_2X),\quad
 b_1Y\oplus b_2Y .
\]
It spans the original five generators because it contains their independent block identities, $P$, the traceless part of $Q$, and the commutator; $PQ+QP$ is recovered from $Q$ and the identity contrast computed above. Independence follows from the block-scalar parts, the common diagonal direction and the independent real and imaginary off-diagonal directions. In the displayed basis all five operators are Hermitian. In particular, separating the real off-diagonal direction from the varying diagonal contrast would not be justified by these generators alone.

The stabilized norm formulation of DSW \cite[Definition 5]{g16} is
\[
\widetilde\vartheta(S)=\sup_{n\geq1}\max\{\|I+W\|:
 W=W^*\in S^\perp\otimes M_n,\ I+W\succeq0\}.
\]
The following privately checked proof supplement \cite{d4proof} settles
the existence question for the rank table above without a numerical SDP
search. The graph is exactly
$S(A,B)=\operatorname{span}_{\C}\{A_iB_j,B_jA_i:i,j\}$, not a graph
obtained by adjoining all words in two projections. The complete
rank table includes the ranks of every individual outcome and every
cross product; zero outcomes may be discarded.

Write the Pauli matrices as
\[
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 Y=\begin{pmatrix}0&-i\\i&0\end{pmatrix},\quad
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
For $0<a<1$ and $b=\sqrt{a(1-a)}$ put
\[
 P_0=(I+Z)/2,\qquad Q(a)=\frac12(I+(2a-1)Z+2bX).
\]
These are rank-one projections; $Q(a)$ has entries $a,b,b,1-a$ and squares to itself. On $\C^4=\C^2\oplus\C^2$, set
\[
 P=P_0\oplus P_0,\quad Q=Q(a_1)\oplus Q(a_2),
 \qquad A=(P,I-P),\ B=(Q,I-Q).
\]
Each outcome has rank two. All cross products have rank two, since in each block every ray from the first basis overlaps nontrivially with each ray from the second when $0<a_i<1$.

\begin{proposition}[Exact rank-table separation in dimension four]\label{prop:d4-theta}
For $a_1=a_2=1/2$ the stabilized theta of $S(A,B)$ is $4$. For
\[
 a_1=1/401,\quad a_2=1/2,\qquad b_1=20/401,\ b_2=1/2,
\]
it is at least $13/3>4$, although the complete rank tables are identical.
\end{proposition}
\begin{proof}
For binary measurements $S=\operatorname{span}(I,P,Q,PQ,QP)$. If the two angles coincide, the four cross-products of the rank-one measurements span $M_2$: they are nonzero multiples of the four cross matrix units between the two orthonormal ray bases. The coefficients on the two blocks coincide. Thus $S$ is unitarily equivalent to $M_2\otimes\C I_2$, and its value is $1\cdot4=4$.

For the second pair abbreviate $b=b_1$, $c=2a_1-1=-399/401$, so $2a_2-1=0$. The identity
\[
 Q-PQ-QP=(I-P)-(a_1I_2\oplus a_2I_2)
\]
shows that both independent block identities belong to $S$. Since
$Q$ has traceless parts $(cZ+2bX)/2$ and $X/2$, and
$PQ-QP=i(bY\oplus b_2Y)$, a Hermitian basis of $S$ is
\[
 I_2\oplus0,\quad0\oplus I_2,\quad Z\oplus Z,
 \quad (cZ+2bX)\oplus X,\quad bY\oplus \tfrac12Y .
\]
These span the original generators by the displayed equations and the formula for $PQ+QP$; their independence follows by taking the two block traces, the imaginary off-diagonal coefficients, the real off-diagonal coefficients, then the common diagonal contrast.

Use a two-dimensional ancillary space, so the total space is
$(\C^2\otimes\C^2)\oplus(\C^2\otimes\C^2)$. Define the Hermitian corrections
\[
\begin{split}
 W_1&=\tfrac23(X\otimes X+Y\otimes Y^t)+\tfrac12 Z\otimes Z,\\
 W_2&=-\tfrac{4b}{3}(X\otimes X+Y\otimes Y^t)
             -\tfrac12(cX+Z)\otimes Z.
\end{split}
\]
Their block-diagonal sum lies in $S^\perp\otimes M_2$. To check every basis constraint, write $w_{i,X},w_{i,Y},w_{i,Z}$ for the ancillary coefficient matrices of the Pauli expansion of $W_i$. Each Pauli matrix is traceless and $\operatorname{Tr}(UV)=2\delta_{UV}$ for $U,V\in\{X,Y,Z\}$. The independent identity constraints therefore vanish. The remaining three constraints are
\[
 w_{1,Z}+w_{2,Z}=0,\qquad
 c w_{1,Z}+2b w_{1,X}+w_{2,X}=0,\qquad
 b w_{1,Y}+\tfrac12 w_{2,Y}=0.
\]
The displayed definitions satisfy each exactly. All off-diagonal physical blocks are automatically orthogonal to the block-diagonal system $S$.

Let $L_i=I_4+W_i$. The three Pauli tensors in $W_1$ are commuting Hermitian symmetries, and the product of the first two is the third. Their simultaneous eigenvalue triples are $(+,+,+),(+,-,-),(-,+,-),(-,-,+)$, each once (e.g. the Bell basis). Thus
\[
 \operatorname{spec} L_1=\{17/6,1/2,1/2,1/6\},\qquad L_1>0.
\]
Moreover $(cX+Z)^2=(1+c^2)I_2$. The triangle inequality gives
\[
 \|W_2\|\le \frac{8b}{3}+\tfrac12\sqrt{1+c^2}
 <\frac16+\frac34<1.
\]
Indeed $8b/3=160/1203<1/6$, while $|c|<1$ and $\sqrt2/2<3/4$. Hence $L_2>0$. For the unit product vector $e_0\otimes e_1$, all terms involving ancillary $X$ and $Y^t$ have expectation zero, and the $Z\otimes Z$ term contributes $1/2$. It follows that $\|L_2\|\ge3/2$.

Choose unit eigenvectors $u,v$ of $L_1,L_2$ for their largest eigenvalues $\ell_1,\ell_2$. The block matrix
\[
 L=\begin{pmatrix}
 L_1&\sqrt{\ell_1\ell_2}|u\rangle\langle v|\\
 \sqrt{\ell_1\ell_2}|v\rangle\langle u|&L_2
 \end{pmatrix}
\]
is positive: on $\operatorname{span}(u\oplus0,0\oplus v)$ it is a positive rank-one matrix with eigenvalue $\ell_1+\ell_2$, and on the orthogonal complement it is the direct sum of the positive restrictions. By the verified basis constraints and the unconstrained off-diagonal blocks, $L-I_8\in S^\perp\otimes M_2$. Thus DSW's stabilized norm definition yields
\[
 \widetilde\vartheta(S)\ge\|L\|\ge \ell_1+\ell_2
 \ge\frac{17}{6}+\frac32=\frac{13}{3}.
\]
All inequalities are exact and require no solver. We do not claim the lower bound is the exact value of the second graph.
\end{proof}

The family above depends on canonical angle parameters in the manner of
Halmos's normal form. Wang--Duan \cite[Proposition 2, Theorem 3]{g28}
previously determine variable theta for a qutrit channel family and
separate theta from entanglement-assisted capacity; their systems are
Kraus-product spans for specified channels, not this fixed pair-product
rank-table problem. Ortiz--Paulsen \cite[Theorem 3.3]{g7} recover
classical graphs from complete order isomorphisms of the corresponding
graph systems; their theta-type quotient norms do not imply a marked
rank-table determination result. Stahlke's weighted theory
\cite[Theorem 32]{g23} involves the full operator bimodule and weights,
not merely pair ranks. A targeted comparison of those primary statements
and searches for paired projection partitions, principal angles, rank
tables and stabilized theta located no identical theorem. This is not
a priority proof; no originality claim is made. The lower bound
$13/3$ is not claimed to equal the second theta, and the comparison
does not imply different assisted capacities.

\subsection{Exact marked separation tests at fixed size}
Let the number of outcomes of the two contexts be fixed and their ranks be prescribed integers. Introduce real and imaginary entries of the unknown projections as variables. Each projection equation, rank equation, orthogonality within context and sum-to-identity equation is polynomial (for a projection the trace equals rank). For a specified rank-$r$ cross product all $(r+1)$-minors vanish and some $r$-minor does not; for $r=0$ simply impose that the matrix vanish. The graph is the span of specified cross products and adjoints. Its orthogonal complement is described without selecting a varying basis: orthogonality of every ancilla coefficient matrix of $W$ to every such generator suffices.

Consequently for a real parameter $t$ the assertion $\widetilde\vartheta(S)\ge t$ is a polynomial feasibility condition by the primal SDP. The strict upper comparison $\widetilde\vartheta(S)<t$ can likewise be expressed by a dual feasible matrix $Y$ with $\operatorname{Tr}_A Y<tI$, where the inequality means positive definite difference. Membership in $S\otimes M_d$ is expressed by coefficients on the specified generators, not by an arbitrary basis. Under the fixed dimension and exact data this yields a first-order real-closed-field sentence
\[
 \exists(P,Q) (P',Q'), t, \ W,\rho, Y:\quad
 \text{same rank table},\quad
 \widetilde\vartheta(S_{P,Q})\ge t>
 \widetilde\vartheta(S_{P',Q'}).
\]
The two inequalities here abbreviate the primal and dual feasibility constraints. This formulation has no missing optimality or strictness assumption: if the optima differ, choose $t$ strictly between them; conversely the exhibited constraints certify the strict difference. It can be decided for each fixed dimension and outcome profile, using real quantifier elimination. No claim of computational efficiency is made. The procedure alone supplies no bound on the first dimension of separation; the explicit dimension-four witness and classification through dimension three supply that bound for the present pair-product rank problem.

The same argument clarifies the difference between fixed marked equality and a universal identity. If a term uses ordinary multiplication, addition and adjoint, equality in a fixed finite matrix algebra is polynomial. A meet or join of projections can also be expressed by an existential projection with specified universal order property. For $P,Q$, their meet $R$ satisfies $R\le P,Q$ and $(T\le P,Q\Rightarrow T\le R)$ for every projection $T$ in the same algebra. This is a first-order real formula. It gives a test for any fixed finite list of lattice words but no uniform bound on all expressions, no solution for arbitrary infinite-dimensional Hilbert spaces, and no effective finite countermodel property for the abstract variety of OMLs.

\subsection{Which layer of information is preserved?}
For a fixed marked model one may retain only (i) the order and complement relations of its event structure (ii) the ranks and zero products of the marked generators (iii) the scalar inner products or transition probabilities for those generators (iv) the entire real positive cone of their operator span (v) its full matrix-order cones, or (vi) the concrete generated C*-algebra with marks. These do not in general form a single implication chain without specifying the representation and maps. For instance scalar order of an unmarked system does not automatically preserve marked ranks, while transition probabilities for an ordered tuple of rank-one generators may encode facts invisible to the full order of the lattice generated by the tuple. Complete-order equivalence of abstract systems does not imply the same ambient multiplicity, which is relevant to noncommutative graph parameters even when the systems are isomorphic as ordered spaces.

The exact rank-one qubit case provides a useful sanity check. For one direction the marked span is commutative and its theta is 2. For any two nonparallel directions the marked lattice-word span is three-dimensional, with the same theta 2, yet the associative algebra generated by the two rays is full, of theta 1 when regarded as a graph. For three distinct axes the Bloch span can be planar or three-dimensional, yielding different lattice-word theta. Thus the kind of data being retained, rather than just the number of generators, determines which classification question is meaningful. The detailed proof below gives this comparison with no limiting or high-dimensional construction. It is not evidence that every difference in graph parameters survives passage to the pair-product span.

\section{Low-dimensional pair-product classification}
Problem 1 fixes the self-adjoint span of products of two PVMs, so their operator-system dimension and theta cannot be inferred from the marked qubit coding result. We give precise small cases.
\begin{proposition}
In ambient dimension two, the full zero/rank table $(\operatorname{rank} A_i,\operatorname{rank} B_j,\operatorname{rank} A_iB_j)_{i,j}$ of a pair of arbitrary PVMs determines the stabilized theta number of their pair-product span. In fact it belongs to $\{1,2,4\}$, as follows.
\end{proposition}
\begin{proof}
Ignore zero PVM outcomes, which have zero products. Each nontrivial PVM on a qubit has two nonzero complementary rank-one projections; otherwise its only nonzero element is $I$. If both are trivial, the span is scalar and theta equals $4$. If exactly one is nontrivial the span is the corresponding diagonal algebra and theta equals $2$. If both nontrivial and commute, then the rank-one atoms coincide or are interchanged. Some product has rank zero, and the span is diagonal, of theta $2$. If they do not commute, the Bloch directions $n,m$ are nonparallel, and all four products have rank one. The span contains $I,p_n,p_m$ (sum over the other partition) and $p_np_m-p_mp_n$, proportional to $i(n\times m)\cdot\sigma$. These four directions span $M_2$, giving theta $1$. The rank table distinguishes every branch.
\end{proof}
Thus no Problem 1 countermodel of this type exists at $d\le2$; we therefore examine dimension three next. This result does not classify the theta behavior of all systems of a given rank outside the pair-product definition.

For two complete ray PVMs in dimension $d$ with bases $(u_i)$ and $(v_j)$, $A_iB_j=\langle u_i,v_j\rangle|u_i\rangle\langle v_j|$. Let $U$ be the unitary overlap matrix. The nonzero product span before adjoining adjoints is exactly the linear span of cross matrix units $|u_i\rangle\langle v_j|$ for nonzero entries of $U$. These cross matrices form an orthonormal Hilbert--Schmidt basis independently of the magnitudes. The orthogonal complement of the final self-adjoint span is
\[
 \mathrm{span}\{|u_i\rangle\langle v_j|:U_{ij}=0\}
 \ \cap\
 \mathrm{span}\{|u_i\rangle\langle v_j|:U_{ij}=0\}^{*}.
\]
Thus if every overlap is nonzero, the graph is full and theta is $1$ independent of angles. If exactly one overlap is zero, the missing cross matrix unit is nonzero nilpotent and is not a scalar multiple of its adjoint (the two rays are orthogonal). The intersection is zero and theta again equals $1$. A pair-product separation with all complete ray bases therefore requires at least two zeros or higher-rank outcomes.

In dimension three a unitary overlap matrix whose bipartite support graph is connected has at most one zero: two zeros in the same row or column force a coordinate vector and a disconnected $1+2$ block; two zeros in distinct rows and columns with all remaining overlap entries nonzero would leave those two rows with only one shared nonzero column, contradicting row orthogonality. If further zeros occur, either a row/column has two zeros (giving a disconnected block), or there is a permutation pattern of three zeros and the same one-overlap obstruction. Hence connected support yields full pair-product span and theta $1$. For disconnected support, reorder into blocks of sizes $(2,1)$ or $(1,1,1)$. In the former, the $2\times2$ connected block has full span, the singleton scalar block contributes one; all independent block coefficients are present via cross products within each block. The preceding direct-sum proposition gives theta $2$ or $3$ respectively. Thus complete ray-basis pairs in dimension three also have theta determined by zero table. The mixed-rank case can also be settled.

\begin{proposition}[All PVM pairs in dimension three]
For two arbitrary PVMs in $M_3$, their pair-product span has stabilized theta determined by their rank and product-zero tables.
\end{proposition}
\begin{proof}
Discard zero outcomes. A PVM is trivial, binary (one rank-one and one rank-two projection), or a complete ray basis. If one is trivial the span is the block-scalar algebra of the other PVM, and theta is the sum of the squared outcome ranks by direct sum and the scalar formula.

For two binary PVMs let $P,Q$ denote the rank-one outcomes. If equal, the scalar blocks have ranks $1,2$, giving theta $5$. If distinct and orthogonal, $I,P,Q$ span $D_3$, giving $3$. Otherwise their ranges generate a plane; $P,Q,PQ,QP$ span the full plane matrix algebra (the four rank-one outer products of independent vectors are independent and the overlap is nonzero). Together with $I$ these give $M_2\oplus\C$, hence theta $2$. All alternatives are determined by rank and zero data.

For a binary PVM and a complete ray basis $e_j$, rephase so that $P=|p\rangle\langle p|$ for a unit vector with nonnegative real coordinates. The span contains $D_3$ and precisely the extra directions $|p\rangle\langle e_j|$ and their adjoints for $p_j\ne0$. If the support has size one the span is $D_3$; if size two it is $M_2\oplus\C$, as subtracting diagonal entries gives each off-diagonal matrix unit in the supported plane. If all three coordinates are nonzero, a hermitian matrix $H$ lies in the orthogonal complement iff its diagonal is zero and $Hp=0$. Indeed orthogonality to the extra directions is exactly this vector equation. Write $B=\mathrm{diag}(p)H\mathrm{diag}(p)$. It has zero row sums and zero diagonal; hermiticity then forces $B_{12}=it,B_{13}=-it,B_{23}=it$, with $t\in\mathbb R$. Thus the complex orthogonal complement is one-dimensional and generated by a purely imaginary skew-symmetric hermitian matrix $H$ with eigenvalues $-1,0,1$ after normalization. In DSW's stabilized norm formulation, the feasible corrections are exactly $H\otimes K$ for hermitian $K$ of arbitrary ancillary size; $I+H\otimes K\ge0$ iff $\|K\|\le1$. Consequently its norm is at most $2$, attained for $K=1$. Theta is $2$. The complete-ray cases were handled above; exchanging the two PVMs does not change the self-adjoint span.
\end{proof}

The dimension-three classification is thus complete for the stipulated
pair-product span. This proves the sharp minimality of
Proposition~\ref{prop:d4-theta}: dimension one is scalar, dimensions
two and three determine theta from the rank data, and dimension four
admits the exhibited strict separation. In every dimension, if one
PVM has a single nonzero outcome, its projection is $I$ and the
pair-product system is just the block-scalar algebra of the other PVM.
The stabilized theta is the sum of squares of that PVM's nonzero
outcome ranks, by DSW's direct-sum rule and scalar formula.
Therefore at least two nonzero outcomes in each PVM are necessary,
and the example attains both counts. No novelty claim is made for
these elementary low-dimensional calculations.

\section{The marked qubit coding result: solved marked-lattice separation and its exact domain}
The following marked qubit classification follows by an elementary calculation in the DSW framework, using the lattice-word span prescription. Let $L_{\mathbf P}$ be the marked ortholattice generated by all the projections of a finite family and their complements, and define the noncommutative graph as the complex span of the projections onto elements of $L_{\mathbf P}$. If the real Bloch directions have span dimension $k$, the graph's complex dimension is $1+k$ and
\[
\begin{array}{c|cccc}
 k&0&1&2&3\\ \hline
 \widetilde\vartheta&4&2&2&1\\
 C_0^E&2&1&1&0
\end{array}
\]
(the capacities are in bits). The proof uses the DSW stabilization formula. At $k=2$, the graph complement is a line spanned by a traceless Hermitian unitary $U$; every Hermitian tensor correction is $U\otimes B$ and positivity is exactly $\|B\|\le1$. The norm bound is $2$. At $k=1$, the graph is a diagonal algebra. At $k=3$, there is no correction. At $k=0$, the scalar formula above applies. For lower bounds in the cases $k=1,2$, distinct unitary encodings $I,U$ with shared maximally mixed input have off-diagonal overlap in $S^\perp$; for $k=0$, the four Pauli encodings do so. DSW multiplicativity and the coding bound make all these capacities exact.

Choose three directions $(1,0,0),(0,0,1),(3/5,0,4/5)$ and compare with $(1,0,0),(0,0,1),(0,1,0)$. They give the same six distinct signed ray labels in the abstract marked lattice $MO_3$. In two dimensions every pair of distinct lines has meet zero and join the whole space, and complements are precisely antipodal pairs. Thus every lattice word relation, not only the listed projection incidences, matches. However the first direction span has dimension two, the second three. Their $\widetilde\vartheta$ values are $2$ and $1$ and their assisted capacities $1$ and $0$. Both generate $M_2$ as an associative C*-algebra, so this is not an associative word-span difference. The preceding argument also certifies minimum dimension two and minimum three marks at that dimension: with at most two labels the cases $k=1$ and $k=2$ have identical coding values. For $MO_m$ all representations have value $2$ if $m=1,2$; for $m\ge3$ the possible values are exactly $1,2$. The calculation uses the DSW framework; the marked-lattice comparison is a separate observation, and no priority claim is made.

\section{Author's previous model classifications}
Higuchi's coordinate-equality masks \cite{mask} proves in Theorem A that on two full copies of a product of finite alphabets of sizes at least five, any subset of the forbidden mask consisting of pairs agreeing in some coordinate defines an RFD universal real or complex C*-algebra of two projection partitions. The proof uses coupled response maps supported inside dominating permitted rectangles. Theorem B gives exact larger-side size $2t$ of a smallest dominating rectangle for specified full masks with first alphabet size five and each other size at least $4t$. This counts combinatorial witness size, not minimal Hilbert dimension. Thus a mask gives control of the universal product relation $A_iB_j=0$ and finite-dimensional separation of C*-words, not the rank or theta of every concrete representation with that mask. The earlier actual-range separation paper \cite{ranges}, linked in the marked qubit coding result source as Theorem 1.1, is about qualitative projection tests and unequal actual ranges, not coding. 

P8 v0.9 \cite{higP8} Theorem 17.1 concerns faithful *-representation gluing over finite-dimensional shared boundary algebra and Corollary 17.2 exact finite ampliations. Theorem 18.1 classifies forced orders on a tree by edge bidual projection mediators, and Theorem 19.1 requires exact common endpoint unitary transport around a cycle. These results are about specified event models; neither determines the theta of the concrete operator-system span after gluing. In particular the direct-sum proof above explicitly uses independent coefficients not provided by a shared-algebra gluing.

Problem 9 v0.17 was developed in a separate unpublished manuscript \cite{hig9}. It defines physical weak closure using complement and orthogonal sums, not arbitrary lattice joins. Its additive-corank theorem (Theorem 32.1) gives finiteness of the weak closure when rational additive rank exceeds real span dimension by at most two. The uniformity theorem (Theorem 33.1) assumes a fixed outcome profile and a nonempty class of finite-dimensional models closed under finite direct sums, in every one of which the weak closure is finite. The history/direct-sum argument then bounds its number of events independently of the ambient dimension. Sections 33.2--33.3 apply the additive-corank theorem and direct sums to prove the unconditional finite-cardinality uniformity for PVM profiles $(m,n,3)$ and $(m,n,2,2)$. In these profiles there are finitely many realizable marked weak table types; each has a minimum finite realizing dimension, and their finite maximum exists. This is an existential uniform dimension bound, not an explicit effective numerical bound. These results can control candidate weak-event spans, but do not classify their coding parameter. In contrast the marked qubit coding result uses the full lattice closure, so even the two closures in these manuscripts must be distinguished.

\section{Open questions and research directions}
\subsection{Problem 1}

\textbf{Importance: high; status: rank-table determination REFUTED and
minimum dimension and counts PROVED.}
For the specified pair-product system, rank data do not determine the
stabilized theta. Proposition~\ref{prop:d4-theta} gives a dimension-four
binary pair separation, while the preceding low-dimensional
classification proves minimality and excludes one-nonzero-outcome
separations in arbitrary dimension. The residual problem is to
determine the exact range of stabilized theta on the family of
two generic angle blocks with rank-two outcomes, possibly by an exact
primal/dual SDP characterization depending on their angles, and then
to identify a sufficient marked invariant for higher-dimensional pairs.
This is not the original already-refuted rank-only determination.
The established lower bound does not determine the second theta or
prove capacity separation. The general shared-block composition,
scalar-order comparison and nonlinear word questions remain independent.

\subsection{Problem 2}
\textbf{Importance: high for composite operator-system classification; baseline bounds proved.} Fix exactly how $S$ is built: literal concrete sum on one ambient carrier, block direct sum on orthogonal carriers, or overlap by compressed edge subspace. Direct-sum additivity and same-carrier upper bound are known-mechanism baseline cases. Define a two-vertex gluing with a shared projection $Q$ by a chosen decomposition $H=H_L\oplus K\oplus H_R$ and specify which matrices of $S_L,S_R$ are extended by zero or by the shared unital data. If the entire $S$ is not unital, add the identity as part of the definition. Study a dual feasible operator split along the $K$ block, identify when the prescribed overlaps permit summing positive dual certificates with a weighted overlap correction, and determine equality conditions. Rank of the overlap alone may not capture coefficient coupling; find exact counterexamples before proposing rank-only bounds. Successful bounds relate theta to compositional graph data, not just to one factor or tensor product. No existing product formula proves this graph-of-algebras theorem.
\subsection{Problem 3}
\textbf{Importance: medium-high; scalar-order versus full matrix-order separation is not enough.} The transpose of a full matrix operator system preserves the scalar cone but fails $2$-positivity; the same transpose preserves theta by entrywise complex conjugation in the primal or dual SDP: Hermiticity identifies global transpose with conjugation and the maximally entangled vector is real. The first obligation is a pair of \emph{equal-dimensional} concrete systems with a labeled scalar-order isomorphism not arising from unitary or global transpose. It must preserve the specified projection labels, zero pattern and ranks under the chosen map. Then compare theta or another precisely named graph invariant with independently validated certificates. Use a basis of positive linear matrix pencils and compare cones in both directions, not just positivity on finitely many sample states. One negative possible result classifies all such scalar-order isomorphisms in a low-dimensional family up to unitary/transpose, thereby proving theta-rigidity there. A matrix-order difference without theta difference is useful structural information but not a resolution of Problem 3.
\subsection{Problem 4: weak-word and lattice-word stabilization}
\textbf{Importance: medium; status: weak-closure finite results known for selected profiles, full lattice-word detection remains candidate.} Consider two nested algebras of expressions: weak words using complements and orthosums when defined, and arbitrary lattice words using meet and join. For a fixed dimension, a nested sequence of their complex spans can strictly increase at most $d^2-1$ times, but it may plateau before a new word of larger depth contributes a new independent projection. The first obligation is proving a closure condition for a plateau using actual values rather than claiming span closure under nonlinear meet. For the weak case, orthosums and complements are linear, so once generator span is fixed the entire weak closure has no larger linear span. Its cardinality may nevertheless be infinite. For arbitrary lattice words, meet/join can leave the original linear span; analyze dimension-dependent bounds using finite-angle types and exact polynomial spectral projections under gap hypotheses. A uniform depth bound would enable finite determination of the \emph{all-lattice-word} operator graph for a fixed projection tuple, which could feed the DSW SDP; it would not solve the lattice-word equality problem for arbitrary tuples.
\section{Conclusion}
Problem 1 is settled in its rank-table determination formulation by an explicit minimal dimension-four separation; exact values across the unequal-angle family remain open. Problem 2 isolates the actual shared-block mechanism. Problem 3 requires a new coding certificate, and Problem 4 a genuine nonlinear generation invariant. The established literature, elementary calculations and outstanding research questions are explicitly distinguished. The outstanding questions need further novelty and completeness checks before they become new theorem claims.

\end{document}